\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Spectral bounds for algebraic graphs and rational Ramsey exponents with two forbidden colours},
 pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory and Ramsey theory},pdfkeywords={Ramsey theory, rooted graphs, rational exponents, spectral bounds}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAff}{\mathbb A}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cH}{\mathcal H}
\newcommand{\RG}{R\Gamma}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\calF}{\mathcal F}
\newcommand{\Tr}{\operatorname{Tr}}
\title{\bfseries Spectral bounds for algebraic graphs and rational Ramsey exponents with two forbidden colours}
\author{Bernardo Quintero\\[-1pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{22 December 2026}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For every rational $\gamma>1$ there is a fixed bipartite graph $H$
such that
\[
                  r(H,H,K_n)=\Theta((n/\log n)^\gamma)
\]
as $n\to\infty$. We answer Yang's rooted-graph question under its
extremal hypothesis, and the same graph realises the diagonal exponent
$\gamma$. The proof combines a square-root bound for the centred
incidence operator after deleting a vanishing fraction of the vertices
with a rooted-embedding bound valid for every prescription of polynomial
values on the edges. Together with independent-set counting and
random-graph extension estimates, these bounds give sharp orders for
the families of Bukh and Conlon when both the number of copies and the
number of colours grow. An application gives the two-forbidden-colour
biclique order at an explicit exponential sufficient threshold.
\end{abstract}

\section{Ramsey numbers}

Which powers of $n/\log n$ can occur in a Ramsey problem with two
forbidden colours? We construct a single fixed bipartite graph for
every rational power greater than one, and track how the same graph
behaves as the number of colours grows.

Let $r_k(H;K_n)$ be the least $N$ such that every $(k+1)$-colouring of
the edges of $K_N$ contains a copy of $H$ in one of the first $k$
colours or a $K_n$ in the last. Thus $r_2(H;K_n)=r(H,H,K_n)$ and the
diagonal number is $R_k(H)=r_k(H;K_2)$. Graphs are finite and simple,
apart from the temporary use of loops in incidence matrices. Copies
are ordinary subgraphs. Logarithms are natural.

\begin{theorem}\label{rational}
For every rational $\gamma>1$ there is a fixed bipartite graph $H$ with
\[
   r_k(H;K_n)=\Theta_{\gamma,B}\big((kn/\log n)^\gamma\big)
               \qquad (2\le k\le n^B)
\]
as $n\to\infty$, for every fixed $B>0$. The same $H$ satisfies
$R_k(H)=\Theta_\gamma(k^\gamma)$ as $k\to\infty$.
\end{theorem}

Yang~\cite[Theorem~1.1]{Y} proved the mixed statement for fixed
$k\ge3$, using the rational extremal exponents theorem of Conlon,
Janzer, Jiang, Kim, Lee, Liu, Longbrake and Yepremyan~\cite{CJ}.
His Question~1.2 asks whether two forbidden colours suffice for
the more general class of rooted graphs used in his proof.
Theorem~\ref{yang} answers this question under its stated extremal
hypothesis.

Yang subsequently obtained the two-forbidden-colour order for
$C_4,C_6,C_{10}$~\cite[Theorem~1.1]{YC}. These are the powers with two
copies of paths of lengths $2,3,5$. His independent-set theorem needs
only a centred spectral bound, even for irregular graphs, when the
degree parameter $d$ satisfies $M^\varepsilon\le d\le\sqrt M$
and the spectral constant is fixed~\cite[Theorem~1.2]{YC}.
Our rooted-graph result also treats $\gamma>2$, where the degree
exceeds $\sqrt M$, and the growing-level argument below requires a
spectral allowance of order $\sqrt w$. We use
\cite[Theorem~4]{Q28} for these regimes.

We use the symmetric random algebraic framework developed by
Chen, Liu, Yang and Ye~\cite{CLYY} and Yang~\cite{Y}. The graph has
a vector of polynomial values attached to each pair of vertices.
Two tasks arise. We need spectral control of one level set for the
mixed problem. To cover every pair in the diagonal problem and to
handle growing powers, we need to control copies even when each edge
has its own prescribed value.

Here is why the distinction between two and three matters. Suppose a
graph on $M$ vertices of density about $1/Q$ avoids $H$. Two random
relabellings suffice if the square of its number of independent
$n$-sets is less than $\binom{M}{n}$. At $n\asymp Q\log Q$, the counting
theorem of~\cite[Theorem~4]{Q28} makes this possible when the centred
adjacency matrix has norm of order $\sqrt{M/Q}$ and suitable common
neighbourhoods are small. Yang's fixed trace moment of order $2h$ gives
an extra factor of $q^{b/(2h)}$ for $M=q^b$, $Q=q^a$. In the two-copy
estimate this would cost a factor of $q^{b/h}$ against a saving of
only $\log Q$. Increasing $h$ with $q$ would change the degree and
hence the forbidden graph in that proof.

We keep the polynomial degree fixed. Deleting a small exceptional
set gives a smooth projection even over the projective boundary.
A cohomological estimate then controls walks of \emph{all} lengths.
We let the walk length tend to infinity with $q$ fixed.

The argument for prescribed values works on the whole affine space.
It compares the rank of the edge equations with the dimension of the
possible vertex placements. The difficult case is when many evaluation
vectors lie in a small subspace. We show that the corresponding vertices
then have too few degrees of freedom to cause a positive-dimensional
family of copies at fixed roots.

\subsection{Rooted graphs and an explicit power}

In a rooted graph $(F,R)$ let $A=V(F)\setminus R$ be the nonempty
internal vertex set. Write $u=|A|$ and let $e_F(S)$ count edges
meeting $S$. Fix integers $b>a\ge1$ and write $\gamma=b/a$. We say
that $(F,R)$ is balanced for $(a,b)$ if
\[
                  e_F(S)\ge\gamma |S|\qquad(S\subseteq A).
\]
The power $F^{(t)}$ identifies corresponding roots in $t$ copies,
with no further identifications. Root--root edges are allowed.
Let $e=e_F(A)$, $e_I=e(F[A])$ and let $r$ count the roots adjacent to
at least one internal vertex. A sufficient threshold is as follows.
Set
\begin{equation}\label{parameters}
\begin{split}
 \ell&=b(r+u)+ae+1,\qquad L=r+\ell u,\qquad d_0=\lfloor a/4\rfloor,\\
 D&=\min\left\{ j\ge1:\binom{j+d_0+1}{d_0+1}>L\right\},\qquad
 h=\left\lceil\frac{4\max\{b,u\}}{a}\right\rceil,\\
 m&=\min\{\max(1,L-2),\,5hD\},\qquad T=2^{\min(ae_I,bu)} m^{bu}.
\end{split}
\end{equation}
The first choice of degree in the minimum uses ordinary interpolation.
The second is useful when many vertices occupy a low-dimensional span.

\begin{theorem}\label{yang}
Let $(F,R)$ be a rooted bipartite graph balanced for $(a,b)$ and fix
an integer $t>T$. Suppose $H=F^{(t)}$ satisfies
\begin{equation}\label{external}
                     \ex(N,H)\ll_H N^{2-1/\gamma}.
\end{equation}
Then $R_k(H)\asymp k^\gamma$ for integers $k\ge2$, and uniformly for $k\ge2$ as $n\to\infty$,
\[
 \max\{k^\gamma,(kn/\log(kn))^\gamma\}\ll r_k(H;K_n)
                   \ll(kn/\log n)^\gamma .
\]
Moreover $R_k(H)\ge(1-o(1))k^\gamma$ as $k\to\infty$.
Constants may depend on the fixed data.
All lower bounds hold without \eqref{external}.
\end{theorem}

The hypotheses of \cite[Theorem~5.1]{Y} give \eqref{external} for
every fixed power. In the construction of~\cite{CJ} we obtain a
simple bound in terms of the reduced fraction $\gamma=b/a$.

\begin{corollary}\label{rationalpower}
For the rooted graph of~\cite[Section~2]{CJ} with $\gcd(a,b)=1$,
every fixed power
\[
                   t>(2048\gamma^2)^{ab}
\]
gives the conclusions of Theorem~\ref{rational}, with constants
allowed to depend also on $t$.
\end{corollary}

\begin{proof}
By \cite[Lemma~2.2, Proposition~2.3 and (4)]{CJ}, the graph is
bipartite and balanced and satisfies \eqref{external} for each fixed
power. We recall its parameters. The initial rooted edge has one
internal vertex. A length-$j$ step replaces each edge by a path with
$j$ edges and adds two roots, each joined to one side of the old
bipartition. The subdivision vertices on root--root edges are roots.
The internal tree stays a tree, since subdivision towards old roots
adds pendant paths. The counts change by
\[
                    (u,e)\longmapsto (u+(j-1)e,u+je).
\]
To reach $(a,b)$, put $v=b-a$, $j=\lceil a/v\rceil$ and
$c=a-(j-1)v$. Recurse on $(c,v)$, where $1\le c\le v<b$ and
$\gcd(c,v)=1$, ending at $(1,1)$. Thus $u=a$, $e=b$, $e_I=a-1$
and $r\le e-e_I=b-a+1$.

It follows that $L\le b+(2b^2+1)a\le(2a+1)b^2$. For $a\le7$ this
is at most $735\gamma^2$. For $a\ge8$ put $j=\lceil36\gamma\rceil$.
Vandermonde's identity gives
\[
 \binom{j+d_0+1}{d_0+1}\ \ge\
 \binom{j}{3}\binom{d_0+1}{3}
 \ \ge\ \frac{j^3a^3}{8\cdot27\cdot64}>3 b^3\ge L .
\]
Here $j\ge36$, $d_0+1\ge3$ and $d_0+1\ge a/4$.
So $D\le37\gamma$ and $h\le5\gamma$, whence $5hD\le925\gamma^2$.
In either case $m\le1024\gamma^2$. Apply Theorem~\ref{yang} and
use $\log(kn)\asymp_B\log n$ in the required range.
\end{proof}

Taking the least such integer $t$ proves Theorem~\ref{rational}.
For comparison,
\cite[Proposition~4.2]{Y} gives finite geometric fibres for a generic
zero level at degree $(br+1)e-1$ after dropping root--root edges
and unused roots. Applying the isolated point estimate of
Section~\ref{sec:patterns} at that degree yields a sufficient power
of size $\exp(O(ab\log b))$ for ordinary extremal lower bounds in this
family. This comparison is an extraction from the proof.
For bounded $b/a$ the bound above is $\exp(O(ab))$.
Throughout, the rational exponent is fixed before the field or the
Ramsey parameters grow.

\subsection{When the power grows}

Assume here that the roots are independent and $e/u=\gamma$.
In this subsection take $b/a=\gamma$ in lowest terms.
Let $\calF_t$ consist of the unions of $t$ distinct copies of $F$
agreeing on an injective placement of the named roots, with arbitrary
other intersections. Each copy is injective, and we distinguish image
subgraphs, so a change of parametrisation alone does not count.
We forget the labels after taking the union. In the notation of
Bukh and Conlon~\cite{BC} this is the family of rooted powers.
Avoiding this family means that at any placement of the roots there
are fewer than $t$ image copies. The extremal and Ramsey notation for
a family means that any member is a forbidden copy.

\begin{theorem}\label{families}
Let $(F,R)$ be a fixed balanced rooted tree as above. Uniformly for
integers $t>T$,
\begin{align}
 \ex(N,\calF_t)&\asymp_F
              \min\{N^2,t^{1/e}N^{2-u/e}\} \qquad(N\ge2),\label{familyext}\\
 R_k(\calF_t)&\asymp_F t^{1/u} k^{e/u}\qquad(k\ge2).\label{familydiag}
\end{align}
For every fixed $B>0$, uniformly for $T<t\le n^B$ and $2\le k\le n^B$,
\begin{equation}\label{familymixed}
      r_k(\calF_t;K_n)\asymp_{F,B} t^{1/u}(kn/\log n)^{e/u}
                   \qquad(n\to\infty).
\end{equation}
\end{theorem}

The lower bounds work for every balanced rooted graph of the indicated
density with independent roots, including an empty root set. In the
extension argument, ungrounded blocks are covered by
\cite[Theorem~1(ii)]{SW}; an empty root set may be replaced by one
unused isolated root. They also hold for the single graph $F^{(t)}\in\calF_t$.
The distinction on the upper side matters. For a path of length $j$
rooted at its endpoints, \eqref{familyext} has factor $t^{1/j}$
before saturation. For the single graph of $t$ internally disjoint
paths, Bukh and Tait~\cite{BT} obtain the larger factor $t^{1-1/j}$
for fixed odd $j\ge3$ and sufficiently large fixed $t$.

For a fixed large power, the order in $N$ in \eqref{familyext} is
due to Bukh and Conlon~\cite{BC}. The upper dependence on $t$ already
follows from their tree count. To get a matching lower bound we
control embeddings simultaneously for all prescribed values on the
edges. A union of $w$ polynomial levels then costs at most $w^e$
in the number of embeddings per choice of roots, while gaining
a factor $w$ in density. In the mixed problem we use this construction
for small $t$ and Spencer's extension theorem for large $t$.
The latter argument includes the following one-colour consequence.

\begin{corollary}\label{one}
For the tree families of Theorem~\ref{families} and every fixed $B>0$,
\eqref{familymixed} also holds for $k=1$, uniformly for integers
$C(\log n)^{u/f}\le t\le n^B$ as $n\to\infty$, with $C$ depending
on $F,B$.
Here $f$ is the smallest increment in cardinality along a maximal
chain from $\varnothing$ to $A$ of sets satisfying
$e_F(S)=\gamma|S|$. One can use any such chain.
In particular if there are no nonempty proper sets with equality,
as happens when $\gcd(e,u)=1$, the lower threshold is $C\log n$.
\end{corollary}

\subsection{Bicliques}

For a star with all leaves rooted, $\calF_t$ consists of a single
biclique. We can lower the sufficient power considerably in this case.
Put $\Lambda=4(135/16)^{1/16}$.

\begin{theorem}\label{exp}
Fix $s\ge2$. For each fixed $B>0$, uniformly for $2\le k\le n^B$
and integers $\min\{(s-1)!, L_2(s)\}<t\le n^B$, as $n\to\infty$,
\[
         r_k(K_{s,t};K_n)\asymp_{s,B} t(kn/\log n)^s.
\]
Here $L_2(s)$ is the explicit integer of \cite[Section~6]{Q24}, with
$L_2(s)\le\Lambda^s 2^{84\sqrt s}$.
\end{theorem}

The factorial range, including the dependence on $t$, is
\cite[Theorem~3]{Q28}. Thus for fixed $s$ the new assertion concerns
only finitely many $t$. The exponential alternative becomes smaller
than $(s-1)!$ from $s=252$ for the explicit $L_2(s)$ of~\cite{Q24}.
For three or more fixed forbidden colours see Alon and R\"odl~\cite{AR},
Chen, Liu, Yang and Ye~\cite[Theorem~1.13]{CLYY} and
\cite[Corollary~4(3)]{Q24}. The question for two forbidden colours
is raised in \cite[Section~9]{CLYY}.

\paragraph{Organisation.}
Section~\ref{spectral} establishes the spectral estimate and
Section~\ref{deletion} applies it to symmetric polynomials.
Section~\ref{sec:patterns} controls all prescribed values on a rooted
graph, independently of the spectral argument. Section~\ref{diagonal}
deduces the extremal and diagonal bounds. Section~\ref{transfer}
combines the two ingredients with the independent-set estimates
of~\cite{Q28} for the mixed problem. Section~\ref{biclique}
uses the spectral estimate on the random slices of~\cite{Q24}.

\section{A norm estimate for incidences}\label{spectral}
Use $J$ for the all-ones matrix. The norm in this paper is the Euclidean operator norm. Our geometric hypothesis concerns the fibres in the first variable, including over points at infinity in the second variable.

\begin{theorem}\label{norm}
Let $U$ be a smooth affine open of pure dimension $s$ in a projective scheme $X\subseteq\PP^N$ over $\FF_q$. In $U\times X$ let $Z$ be the zero scheme of $c$ symmetric bilinear forms over $\FF_q$ in the projective coordinates, with $1\le c\le s$. Suppose $g:Z\to X$, the second projection, is smooth of relative dimension $d=s-c$. Let $A$ on $U(\FF_q)$ be its incidence matrix, including the diagonal.

Suppose $U$ has a closed affine presentation in $b_0\ge1$ coordinates, with the equations for $U$ and the incidences on $U\times U$ in these coordinates of degrees at most $D_0\ge1$. The equations must cut out the indicated geometric sets, at least set-theoretically. Then
\[
       \|A-q^{-c}J\|\le (1+q^{-1/2})(24D_0+12)^{b_0}q^{d/2}.
\]
\end{theorem}

For example, requiring the stated smoothness only over $U$ would be insufficient. On $U=\AAff^s\subset\PP^s=X$, $s\ge2$, take the relation $X_1Y_0+X_0Y_1=0$. The second projection over $U$ is smooth of relative dimension $s-1$. On mean-zero functions of the first affine coordinate the centred matrix is $q^{s-1}$ times reflection. Above $Y_0=Y_1=0$ the entire affine chart is a fibre.

The strategy is to realise the centred operator, up to sign, by a complex on a complement. An affine support bound then holds for all its iterates. We calculate traces using two proper projections and bound their spectra on walks by compactly supported cohomology. The necessary growth in the walk length is exponential with a fixed base.

\subsection{Localisation on the complement}
Work in the bounded constructible $\overline{\QQ}_\ell$-adic derived category, $\ell$ prime to $q$. Use geometric Frobenius, so $(1)$ gives a factor $q^{-1}$. We use the standard localisation triangles and smooth pullback formula \cite[\S\S1.4.3.4, 4.2.4]{BBD}, and compact base change and composition of direct images with proper
support \cite[Expos\'e~XVII, \S5; Expos\'e~XVIII, \S3]{SGA4}.
For constructible $\ell$-adic derived coefficients we use
\cite[\S\S2.2.12--2.2.18]{BBD}; the trace formula is
\cite[Theorem~1.5.2.2]{Conrad}, with scalar extension from a finite
extension of $\QQ_\ell$ when needed.

Write $j:U\hookrightarrow X$, let $r,\pi$ be the projections from $U\times X$ to $U,X$ respectively, and let $i:Z\hookrightarrow U\times X$, $k:W\hookrightarrow U\times X$ be the closed immersion and complementary open immersion. Put $p=ri$. For a complex $P$ on $U$ set $E=j_!P$ and define
\[
\begin{split}
 \mathcal K P&=Rp_*g^*E[d],\\
 \mathcal L P&=Rr_*\pi^*E[s+c-1](c),\\
 \mathcal T P&=R(rk)_*k^*\pi^*E[s+c-1](c).
\end{split}
\]
Since $\pi$ is smooth of relative dimension $s$ and $\pi i=g$, transitivity of exceptional pullback gives
\[
 i^!\pi^*E=i^!\pi^!E[-2s](-s)
           =g^!E[-2s](-s)=g^*E[-2c](-c).
\]
We used smoothness of $g$ on the entire target. This calculation allows singularities of $X$ outside $U$. Apply $Rr_*[s+c-1](c)$ to the localisation triangle
\[
           i_*i^!\pi^*E\longrightarrow\pi^*E
                      \longrightarrow Rk_* k^*\pi^*E\longrightarrow
\]
and rotate once, using $s+c-1-2c=d-1$. This yields
\begin{equation}\label{triangle}
      \mathcal L P\longrightarrow\mathcal T P
          \longrightarrow\mathcal K P\longrightarrow\mathcal L P[1].
\end{equation}
The maps $r,p$ are proper. Let $a:Z\cap(U\times U)\hookrightarrow Z$
be the inclusion and $g_U$ the second projection on this open, with
target $U$. Then $g^*j_!P=a_!g_U^*P$ and
\[
               \mathcal K P=R(pa)_! g_U^*P[d].
\]
Likewise $\mathcal L$ is a compact direct image from $U\times U$,
with the indicated shift and twist. The nonproper star pushforward
defining $\mathcal T$ is used only for support. All fibrewise trace
calculations will use the two compact direct images.

\subsection{Support and powers}
For any such complex put
\[
       h(P)=\max_j \{j+\dim\Supp\cH^j P\},
\]
where empty support contributes $-\infty$. The support condition in \cite[(4.0.1$'$)]{BBD} says that $h(P)\le0$ characterises the nonpositive aisle of the middle perverse $t$-structure. Artin's affine theorem in \cite[Theorem~4.1.1 and \S4.2.3]{BBD} implies that if locally over an affine cover of the target a map $f$ has inverse images covered by $c$ affine opens, then
\[
                   h(Rf_*P)\le h(P)+c-1 .
\]
Here the schemes are separated of finite type, so intersections in the cover are affine. The estimate also follows from the affine case by the covering spectral sequence.

For $rk:W\to U$ such a cover is given by the $c$ nonvanishing conditions of the bilinear forms. On an affine chart trivialising the first line bundle, each is a distinguished open in the projective target over that chart. Restriction to an open and extension by zero do not increase $h$, while $\pi^*$ increases it by at most $s$. The shift $[s+c-1]$ therefore gives
\[
                          h(\mathcal T P)\le h(P).
\]
For $x,y\in U(\FF_q)$ let $\delta_y$ be the degree-zero skyscraper with constant coefficient at $y$. For every $w\ge1$,
\begin{equation}\label{support}
         H^j((\mathcal T^w\delta_y)_{\bar x})=0\qquad(j>0).
\end{equation}

\subsection{Traces of walks}
Expand the $w$ applications of $\mathcal T$ using \eqref{triangle} one at a time, applying the remaining exact functors of triangulated categories and taking the stalk at $\bar x$. For alternating traces the contributions of the $2^w$ words in $\mathcal K,\mathcal L$ add. For an individual cohomological degree $j$, the eigenvalue multiset on the middle term of a triangle is contained, with algebraic multiplicity, in the multiset union for the outer terms in degree $j$. This follows from the long exact sequence by taking the image from the first term and the quotient by that image. These operations are Frobenius equivariant.

A word using $v$ copies of $\mathcal L$ has stalk on input $\delta_y$ equal to
\begin{equation}\label{word}
       \RG_c(Y_{\overline{\FF}_q},\overline{\QQ}_\ell)
                    [wd+(2c-1)v](cv).
\end{equation}
Here $Y$ parametrises walks $x=x_0,x_1,\ldots,x_w=y$ in $U$, imposing the incidence at the $\mathcal K$ steps and no relation at the other steps, from output to input. This follows by successive compact base change, composition of compact direct images and addition of the shifts and twists. Vertices may repeat. The trace formula gives
\[
 \sum_j(-1)^j\Tr\big(\Frob_q\mid H^j((\mathcal T^w\delta_y)_{\bar x})\big)
                    =(-1)^{wd}\big((A-q^{-c}J)^w\big)_{xy}.
\]
Indeed every unrestricted step supplies an extra sign and $q^{-c}$. The word expansion respects the order of multiplication.

By \eqref{support} only $j\le0$ on the left can contribute. In those degrees every Frobenius eigenvalue of \eqref{word} has absolute value at most
\[
               q^{(j+wd+(2c-1)v)/2-cv}\le q^{wd/2-v/2}
\]
under a complex embedding, by Deligne \cite[Corollaire~3.3.4]{Deligne} applied to constant coefficients. Positive-degree terms of the individual words need no estimate. We used the support of the middle complex first and the degreewise eigenvalue inclusion second.

For $w\ge2$ the scheme $Y$ is closed in $\AAff^{(w-1)b_0}$ with defining degrees at most $D_0$. The endpoints are fixed. Wan and Zhang \cite[Corollary~1.1.4]{WZ} bound the total compact Betti number by $3C^{w-1}$, where $C=(24D_0+12)^{b_0}$. The bound allows any number of equations and applies over the algebraic closure. One may pass to the reduced scheme. If the affine presentation has
no equations, add the zero equation to meet the nonempty-list convention
in that bound. Summing over words now gives
\[
        \left|\big((A-q^{-c}J)^w\big)_{xy}\right|
              \le 3C^{w-1} q^{wd/2}(1+q^{-1/2})^w.
\]
The matrix is real symmetric. For even $w$, the sum of the diagonal entries of its $w$th power bounds its norm to power $w$. With $q$ fixed let $w$ tend to infinity through even integers after taking $w$th roots. This eliminates the factor $3|U(\FF_q)|$ and proves Theorem~\ref{norm}, $U(\FF_q)=\varnothing$ being immediate.

\section{Smooth affine opens for symmetric polynomials}\label{deletion}
Here $q$ may be any prime power. All dimensions below are geometric. We record the uniformity convention for random parameter counts. A fixed constructible family over a fixed prime field has $O(q^e)$ rational points in any member of dimension at most $e$, uniformly in its parameters. This also holds for a fixed family over $\ZZ$ as the characteristic varies. Indeed a constructible presentation splits into finitely many sets defined by equations and a single inequation. The closure of each such set is a union of components of the equations.
A specialised zero polynomial imposes no condition and contributes degree
factor one; a nonzero constant makes the intersection empty. Apply the cumulative degree and point bounds in \cite[Theorems~1.1 and 2.1]{LR}. We use Chevalley's theorem and constructibility of geometric fibre dimension \cite[Tags 054K, 05F8 and 05F9]{Stacks}, splitting into locally closed pieces as necessary.

\begin{lemma}\label{smoothing}
Fix $b>a\ge1$ and $m\ge1$. Take $a$ independent uniform symmetric forms $P_i$ of bidegree $(m,m)$ in the coordinates of $\PP^b\times\PP^b$. On affine points put $A_{xy}=1$ when all the forms vanish at $(x,y)$, and zero otherwise. With probability $1-O(1/q)$, some principal affine open $U\subseteq\AAff^b$ of bounded presentation has
\[
    |U(\FF_q)|=q^b-O(q^{b-1}),\qquad
    \|A[U(\FF_q)]-q^{-a}J\|\ll q^{(b-a)/2},
\]
where the brackets restrict both indices. Constants depend only on $a,b,m$.
\end{lemma}

\begin{proof}
Use the degree-$m$ Veronese embedding and take $X$ to be the image of $\PP^b$. If $V$ is the vector space of evaluation vectors, each coefficient block is a uniform functional on $\Sym^2 V$. This is the full space of swap-invariant biforms also in characteristic two: its integral monomial basis uses no division by two. Write $v_x$ for the evaluation at $x$.

Let $P=(P_i)$ range over a parameter space of dimension $N$. For each affine $x$ and each projective $y$, including $y=x$, the value and $b$ first derivatives in the first variable impose $b+1$ independent tests on one coefficient block. Indeed $v_x$ and its $b$ affine derivatives are independent by the constant and linear coordinates. Multiplication by a representative $v_y\ne0$ in the symmetric algebra is injective on their span. These derivatives keep $y$ fixed.

At each $(x,y)$, vanishing of all values costs $a$ dimensions. Failure of full rank of the $a$ by $b$ first derivative matrix costs a further $b-a+1$, by the determinantal codimension. Thus the closed incidence of such triples $(P,x,y)$ has dimension at most $N+2b-(b+1)=N+b-1$. Its projection to $(P,x)$ is closed since $y$ ranges over a projective space. To obtain a uniform degree bound, form this closed incidence and its
proper projection over $\ZZ$. Taking the underlying image commutes
set-theoretically with base change, since nonemptiness
of a geometric fibre is unchanged under extension. The dimension count
makes the projected set proper in every characteristic. Thus among
a fixed finite set of integral equations defining it, some $f(P,x)$
has nonzero reduction in the given characteristic. For all but an
$O(1/q)$ fraction of $P$ the resulting polynomial in $x$ is nonzero,
by applying the polynomial root bound to one nonzero coefficient.

Take $U=\{x:f(P,x)\ne0\}$ and use the closed presentation with one extra coordinate $z$ and equation $zf(P,x)=1$. This loses $O(q^{b-1})$ rational points. Wherever all equations vanish on $U\times X$, their first derivatives have full rank. The invertible Jacobian minors give standard smooth presentations
over a chart of the second factor \cite[Tag~00T7]{Stacks}, hence smoothness of the second projection of relative dimension $b-a$. Apply Theorem~\ref{norm} with $s=b,c=a$.
\end{proof}

\section{Prescribing the value on every edge}\label{sec:patterns}

We now need a different property of the same symmetric forms. For this
part we delete no points. Drop root--root edges and roots adjacent to
no internal vertex. This preserves every balance inequality. An
embedding of an original power restricts to one of the reduced power,
since the internal vertices have not changed. We use $F$ for the
reduced graph in this section.

Write $P=(P_1,\ldots,P_a)$ for the random forms of Lemma~\ref{smoothing}
and $N$ for the dimension of their coefficient space. We work in the
affine chart over an algebraic closure. Prescribe distinct labels
$x_v\in\AAff^b$ for the roots. For each edge $f=vw$ independently
prescribe a vector $z_f\in\AAff^a$. An extension assigns labels to
the internal vertices, injectively on the whole graph, with
\[
                       P(x_v,x_w)=z_f\qquad(f=vw).
\]

\begin{theorem}\label{patterns}
Let $(F,R)$ be a finite simple rooted graph balanced for the integers
$b>a\ge1$, with nonempty internal set, and use the parameters of
\eqref{parameters}. For any prime power $q$ and the random symmetric
forms above, the following holds with
probability $1-O_{F,a,b}(1/q)$. For every geometric placement of the
roots and every geometric prescription of the $e$ edge values, there
are at most $T$ extensions. The same conclusion holds simultaneously
if any proper subset of the internal vertices is made into roots and
edges between roots are discarded. In this last assertion, with $u'$
internal vertices and $e_I'$ edges between them, the bound is
$2^{\min(ae_I',bu')}m^{bu'}$.
\end{theorem}

For example, fix an internal vertex of degree $v$. Make all other
vertices roots. Discard all unused roots.
For any $v$ distinct prescribed neighbours and any assignment of
values to their edges there are at most $m^b$ possible centres. This will give a common-neighbour
bound uniform in the power $t$.

\subsection{What must be ruled out}

It suffices to rule out a positive-dimensional fibre of injective
extensions, uniformly in the data. All such tests are constructible
by the dimension and projection facts in Section~\ref{deletion}.
We bound the dimension of the exceptional coefficient set by $N-1$
in every characteristic. The uniform point bound then gives the
probability estimate.

Once all fibres are finite, an extension is an isolated geometric point
of the edge equations in $bu$ coordinates. Indeed, injectivity is open,
so a positive-dimensional component through an extension would meet
this open set in positive dimension. The equations for internal edges
have degree at most $2m$, the others at most $m$. By balance there
are at least $bu$ equations. The product of the $bu$ largest degree
bounds is at most $T$.

For clarity, the isolated point bound here allows components of positive
dimension on the collision loci. Intersect affine space successively
with the equations, keeping a tree of irreducible components. A component
contained in the next hypersurface is retained. Otherwise its nonempty
children drop dimension by one. A zero equation leaves a component
unchanged; a nonzero constant has no children. For a genuine hypersurface,
the sum of the child degrees is at most
the parent degree times the degree bound, by B\'ezout~\cite[Theorem~1.1]{LR}.
Divide each degree by the product of the bounds at dimension drops
along its path. The sum of these weights never increases. Each isolated
point occurs on a path with $bu$ drops. This proves the assertion.

The same dimension proof will work with any additional roots. For
such a graph retain the \emph{original} $\ell,L,h,D,m$ throughout.
The new number of edges to prescribe is at most $e$, the total
number of positions is at most $r+u$ and the number of positions
in $\ell$ copies with common roots is at most $L$. Balance holds on
every remaining internal subset. There are only finitely many choices,
so it suffices to prove the dimension bound for the original graph.

\subsection{An argument at large degree}

Suppose $m\ge L-2$. On any set of at most $L$ distinct affine points,
evaluation on all unordered pairs of distinct points is onto for a
single symmetric biform. To isolate the pair $x,y$, take for each
other point a linear polynomial vanishing there and nonzero at both
$x$ and $y$. Their product $f$ gives the separator $f(X)f(Y)$ after
homogenisation.

Consider $\ell$ extensions at the same roots with the same prescription.
As in the overlap count of Bukh and Conlon~\cite[Lemma~2.2]{BC} and the
dimension argument of Yang~\cite[Proposition~4.2]{Y}, allow arbitrary
coincidences between different extensions. On a stratum of fixed
coincidences write $I$ for the set of distinct internal labels and
$E$ for the union of the image edges. When adding an extension, every
edge meeting a newly used label is new. Balance therefore gives
$a|E|\ge b|I|$. The linear constraints on the coefficients have rank
$a|E|$. Incompatible prescriptions on repeated edges give no solution.
Counting the roots and prescriptions as variables, the incidence has
dimension at most
\[
               N+b(r+|I|)+ae-a|E|\le N+br+ae .
\]
Over a bad coefficient tuple some fixed choice of roots and values
allows at least $\ell$ dimensions of extensions, by taking the
$\ell$th Cartesian power. Since $\ell>b(r+u)+ae$, projection gives
the desired bound.

\subsection{Reducing the degree}

It remains to prove the bound for $m=5hD$. Interpolating at all labels
of all copies may now be impossible. We first exclude pairs of moving
endpoints for which both evaluation spans are small. This will let us
separate one copy from the others. Within a copy, labels that cost
little rank will also have little freedom of movement.

Let $v_j(x)$ be the vector of all monomials through degree $j$ at $x$.
Write $\rho_j(S)$ for the dimension of the span of $v_j(S)$, and
$\rho_j(S\mid C)$ for its rank modulo the span of $v_j(C)$. An edge
evaluation in bidegree $(j,j)$ is the product $v_j(x)v_j(y)$ in the
symmetric square. We will use the following elementary facts.
\begin{enumerate}
\item The preimage under $v_D$ of any linear space of dimension at most
$L$ has dimension at most $d_0$. Otherwise on some irreducible component
we could choose $d_0+1$ algebraically independent coordinate functions.
Their monomials through degree $D$ are independent, contrary to
\eqref{parameters}.
\item On an irreducible affine variety $Z$,
$\rho_{jD}(Z)\ge1+j(\rho_D(Z)-1)$. Indeed, for nonzero subspaces
$U,V$ of its coordinate ring of finite dimension, multiplication has
image span of dimension at least $\dim U+\dim V-1$. If multiplication is injective, this follows from
$(\dim U)(\dim V)\ge\dim U+\dim V-1$. Otherwise the projectivised
kernel in $\PP(U\otimes V)$ misses the Segre variety, since the ring
is a domain. Apply the projective dimension theorem and iterate on
the restricted polynomials.
\item If products of pairs of nonzero vectors span a space of dimension
$g$ in a symmetric square, all their factors span at most $2g$ dimensions.
Choose $g$ basis products and let $W$ be the span of their factors.
In the symmetric algebra, degree in variables complementary to $W$
is additive on nonzero products. Each product lies in $\Sym^2 W$,
so both factors belong to $W$. This works also in characteristic two.
\end{enumerate}

\begin{lemma}\label{pair}
Outside a coefficient set of dimension at most $N-1$, the following
holds for every $z\in\AAff^a$. If an irreducible family of pairs
$(x,y)$ satisfying $P(x,y)=z$ has a moving endpoint, then at least one
of the two endpoint sets has $\rho_D>L$.
\end{lemma}

\begin{proof}
Suppose the two ranks $t_1,t_2$ are at most $L$, and put
$p=\max(t_1,t_2)\ge2$. The closures of the projected endpoint sets are
irreducible. By the last two facts, the edge evaluations span at least
\[
            \frac{1+5h(p-1)}2\ \ge\ \frac{5hp}4
\]
dimensions. Choose $\nu=\lceil5hp/4\rceil$ pairs with independent
evaluations.

We count only finite witnesses. Choose $t_i$ points whose degree-$D$ evaluation vectors form a basis of
the evaluation space of endpoint $i$, at a cost of at most $2bp$
dimensions. Each of the $2\nu$ endpoints is now restricted to the
preimage of its specified span and costs at most $d_0$ dimensions.
The $\nu$ independent evaluations cost $a\nu$ equations and the
common value $z$ costs $a$ parameters. This incidence of witnesses
is constructible, since span membership and independence are rank
tests. Its dimension is at most
\[
             N+a+2bp-(a-2d_0)\nu
            \le N+a-bp/2\le N-1,
\]
using $a-2d_0\ge a/2$, $h\ge4b/a$, $p\ge2$ and $b>a$.
Project and take the finite union over the ranks.
\end{proof}

\subsection{Interpolation inside one placement}

We record the linear form of the matroid partition argument
of Edmonds~\cite{Ed}. For vectors indexed by a finite set $B$ with
rank function $\rho$, one can cover $|B|-\delta$ indices by $h$
disjoint independent sets, where
\[
                    \delta=\max_{S\subseteq B}(|S|-h\rho(S)).
\]
Here is a short proof. In the direct sum of $h$ copies of the ambient
space and one space of dimension $\delta$, associate to each index
the span of its $h$ copies together with that last space. The sum of
the subspaces associated with $S$ has dimension at least $|S|$.
They therefore have independent representatives. Indeed, induct on
the number of subspaces. A nonempty proper subfamily attaining equality
can be solved first, then the rest in the quotient by its sum. If
there is no such subfamily, take any nonzero representative of one
subspace and quotient by its span. The remaining
bounds still hold. The cases of zero and one subspaces are immediate.
In a finite-dimensional ambient space, expand a nonzero minor of the
representatives by multilinearity. This gives a choice of single copies or auxiliary basis vectors still
independent. At most $\delta$ use the auxiliary space, as claimed.

\begin{lemma}\label{separator}
Let $h,j\ge1$ be integers. If a finite set $H$ of distinct affine
points satisfies $|Y|\le h\rho_j(Y)$ for every $Y\subseteq H$,
then its evaluations at degree $(2h-1)j$ are linearly independent.

Let $C,B$ be disjoint finite sets of distinct affine points and choose
$S\subseteq B$ maximising $|S|-h\rho_j(S\mid C)$.
Then the evaluations of $B\setminus S$ at degree $2hj$ are independent
modulo the evaluations of $C\cup S$. If $C$ is empty, $S$ contains
$h$ disjoint bases of its degree-$j$ span.
\end{lemma}
\begin{proof}
First suppose a set $H$ satisfies $|Y|\le h\rho_j(Y)$ for all
$Y\subseteq H$. Fix $p\in H$. Each nonempty $Y\subseteq H\setminus\{p\}$
has rank $v\ge1$ modulo $v_j(p)$, as the vectors include the constant
and linear coordinates. Since $|Y|+1\le h(v+1)$, we have
$|Y|\le(2h-1)v$. Partition $H\setminus\{p\}$ into $2h-1$ independent
sets in this finite-dimensional quotient, using the partition argument
with parameter $2h-1$. For each set a degree-$j$ polynomial vanishes
on it and is nonzero at $p$. Their product separates $p$ in $H$.

For $H=B\setminus S$, maximality gives the stronger condition
$|Y|\le h\rho_j(Y\mid C\cup S)$ for every $Y\subseteq H$. Apply the
preceding argument in the original space. One more degree-$j$ factor
kills $C\cup S$ and is nonzero at $p$, by the stronger condition on
the singleton. This proves independence modulo the indicated span.

When $C$ is empty the maximum deficiency on subsets of $S$ is
$|S|-h\rho_j(S)$. The partition argument thus gives $h\rho_j(S)$
indices in $h$ disjoint independent sets. Each must be a basis.
\end{proof}

In what follows put $M_0=2hD$. We identify positions with their
distinct labels in a single placement. Some internal positions may
have been fixed. Let $C$ be the roots and all fixed positions, and
$B$ the remaining internal positions. We count just the edges meeting
$B$, and call the rank of their degree-$M_0$ products $g$.

\begin{lemma}\label{placement}
For fixed $C$, the placements of $B$ with product rank $g$ have
dimension at most $ag$.
\end{lemma}

\begin{proof}
Choose $S$ by Lemma~\ref{separator} with $j=D$ and put $H=B\setminus S$,
$p=\rho_{M_0}(S)$. We prove separately that the dimension is at most
$b|H|+ap/2$ and that $g\ge\gamma|H|+p/2$. All choices of subsets,
bases and ranks can be made on finitely many constructible strata,
using the corresponding minors.

\paragraph{Cost of the positions.}
Allow $b|H|$ parameters for $H$. Inside $S$, choose $W$ maximising
$|W|-h\rho_1(W)$, this time without fixing any points. Put
$\rho=\rho_1(W)$ and $Y=S\setminus W$. By Lemma~\ref{separator},
$W$ contains $h$ disjoint bases at degree one. Their union satisfies
the subset condition in the first paragraph of its proof, so these
$h\rho$ points have independent evaluations through degree $2h-1$.
The labels in $Y$ are independent modulo $W$ at degree $2h$. Thus
\begin{equation}\label{rankW}
                            p\ge h\rho+|Y|.
\end{equation}
Placing $\rho$ points of $W$ spanning its affine hull costs at most
$b\rho$ parameters and each remaining point costs at most $\rho-1$.
The total is at most $(b+u)\rho$, also valid for empty $W$.

Set $\sigma=\rho_D(Y\mid C\cup W)$. Comparing $S$ with $W$ in the
first maximisation gives $|Y|\ge h\sigma$. Choose $\sigma$ labels to
represent a basis of this quotient. Each remaining point of $Y$
maps under $v_D$ into a space of dimension at most $|C|+|S|\le L$.
By the first fact in the degree reduction, its cost is at most $d_0$.
In total $S$ costs at most
\[
        (b+u)\rho+(b/h+d_0)|Y|
          \le (a/2)(h\rho+|Y|)\le ap/2,
\]
by the choice of $h,d_0$ and \eqref{rankW}.

\paragraph{Rank of the edges.}
Let $S_0\subseteq S$ consist of the positions with all neighbours in
$H$, and put $p_0=\rho_{M_0}(S\mid S\setminus S_0)$. Among edges in
$C\cup S$ meeting $S$, the factors include all of $S\setminus S_0$.
Their product rank is at least $(p-p_0)/2$ by the symmetric-square
fact. Choose $I\subseteq S_0$ giving a basis of the quotient of
dimension $p_0$.

By the first application of Lemma~\ref{separator}, the vectors for
$H$ are independent modulo those for $C\cup S$. For $x\in H$ let
$r_x$ be the degree-$M_0$ rank of its neighbours in $C\cup S$. The
edges meeting $H$ contribute exactly
\[
                       e(F[H])+\sum_{x\in H}r_x
\]
additional dimensions. Indeed, extend a basis of the span for $C\cup S$
by the vectors for $H$. In the symmetric square the products of two
$H$ vectors are separate basis monomials, and each $x\in H$ has its
own block of products with the old basis.

Let $U$ be the set of $x\in H$ with at most $M_0+1$ neighbours in
$C\cup S$ and $V=H\setminus U$. For $x\in U$, ordinary interpolation
gives full rank on these neighbours. For $x\in V$ it gives
$r_x\ge M_0+1\ge2\gamma$. Also $r_x\ge |N_F(x)\cap I|$ by
independence. Averaging these two bounds gives
$r_x\ge\gamma+|N_F(x)\cap I|/2$ on $V$.
Writing $w$ for the number of edges from $V$ to $I$ and dropping the
edges inside $V$, the additional rank is at least
\[
                  e_F(U)+\gamma|V|+w/2.
\]
Now $e_F(U)\ge\gamma|U|$, while
$e_F(U)+w=e_F(U\cup I)\ge\gamma(|U|+p_0)$, since every neighbour
of $I$ lies in $H$. Averaging gives an additional rank of at least
$\gamma|H|+\gamma p_0/2$. Adding $(p-p_0)/2$ proves the claim.
\end{proof}

\subsection{Separating the placements}

\begin{proof}[Completion of the proof of Theorem~\ref{patterns}]
Take $m=5hD$. Outside the exceptional set of Lemma~\ref{pair}, suppose
some roots and edge values admit a positive-dimensional irreducible
component $Z$ of injective extensions. Add all positions constant on
$Z$ to $C$, leaving a nonempty set $B$ of moving positions. Each edge
meeting $B$ has an endpoint whose projected labels on $Z$ have
degree-$D$ rank greater than $L$, by Lemma~\ref{pair} applied to its
prescribed value.

Consider $\ell$ placements in $Z$. On a dense open of $Z^\ell$, for
each edge meeting $B$ in each placement, at least one endpoint maps
under $v_D$ outside the span of the labels of $C$ and the moving
labels of all other placements. Indeed, fixing the other placements
gives a span of dimension at most $L$, so this can be done for the
specified high-rank endpoint. On the open stratum where the other
span has maximal rank the condition is open by minors. Intersect
the finitely many dense opens, using irreducibility of the product.

We impose only this finite span condition on the injective placements,
allowing all choices of $C$ and all parameters to vary. This condition
is constructible: stratify each span by its exact rank, then require
an appropriate nonzero minor of one larger size. For any one of the
placements take a polynomial $f$ of degree at most $D+1$ vanishing
on $C$ and all the other placements, such that $f(x)+f(y)\ne0$ for
each of its edges $xy$ meeting $B$. For one edge a degree-$D$
functional separates the distinguished endpoint from the specified
span. Multiply by an affine linear factor vanishing at the other
endpoint and nonzero at the first. Thus each undesirable equality
defines a proper hyperplane in the allowed polynomial space.
Their finite union is proper over the algebraic closure.

Multiplying a symmetric biform of bidegree $(M_0,M_0)$ by
$f(x)+f(y)$, then homogenising, is allowed since $M_0+D+1\le m$.
This operation isolates the chosen placement and scales its
evaluations by nonzero factors, including in characteristic two.
Consequently the full rank across the $\ell$ placements is at least
the sum of their individual degree-$M_0$ ranks. For fixed $C$, by
Lemma~\ref{placement} the $a$ coefficient blocks thus impose at
least as many independent conditions as the dimension of the moving
labels. More precisely, stratify by the individual ranks $g_i$.
Those labels contribute at most $a\sum_i g_i$ dimensions, and with
the prescriptions fixed the coefficient fibre has dimension at most
$N-a\sum_i g_i$ if nonempty.

After charging at most $b(r+u)$ dimensions for $C$ and $ae$ for the
edge values, the incidence has dimension at most $N+\ell-1$.
Over every bad coefficient tuple under consideration, the unstratified
incidence (the finite union of the rank strata) has a fibre of dimension
at least $\ell$, coming from the dense open of $Z^\ell$.
Projection and the finite union over the sets of constant positions
finish the proof.
\end{proof}

\section{Extremal and diagonal bounds}\label{diagonal}

For $\mathcal L\subseteq\FF_q^a$ define the graph $G_{\mathcal L}$
on $\FF_q^b$ by joining $x\ne y$ if $P(x,y)\in\mathcal L$. For $t>T$ set
\[
                       w=\left\lfloor
                       ((t-1)/T)^{1/e}\right\rfloor .
\]
Then $w\asymp_{F,a,b} t^{1/e}$ and $Tw^e<t$. Work with an outcome
of Theorem~\ref{patterns}. If $|\mathcal L|\le w$, at fixed roots
there are at most $Tw^e$ embeddings of the reduced graph, since each
embedding specifies one pattern on its $e$ edges. Thus
$G_{\mathcal L}$ avoids the power of the original graph and, for
independent roots, avoids $\calF_t$ as well.

\subsection{Using the whole affine space}
If $q^a\le kw$, group all $q^a$ levels into $k$ sets of size at most
$w$. This gives a colouring of all pairs. Taking the largest prime
$q\le(kw)^{1/a}$ and using the prime number theorem gives
\begin{equation}\label{diaglower}
             R_k(F^{(t)})\ge (1-o(1))(kw)^\gamma
                   \qquad (kw\to\infty).
\end{equation}
The same inequality holds for $R_k(\calF_t)$ when the roots are
independent. The factor $1-o(1)$ is a lower bound for the leading
coefficient; no matching leading constant is asserted.
When $e/u=\gamma$ it gives the lower side of \eqref{familydiag}.

For an extremal lower bound take the least prime $q$ with $q^b\ge N$
and select the $\min(w,q^a)$ most frequent levels on unordered pairs.
Their union has density at least $\min(1,w/q^a)$. A uniform $N$-subset
preserves this density in expectation. Since $q^b\sim N$, this proves
the lower side of \eqref{familyext} for large $N$, with the constants
uniform in $t$. For bounded $N\ge2$, one edge suffices after adjusting
the constant, as every internal vertex has degree at least two.

\subsection{Tree counting}

Here $F$ is a tree as in Theorem~\ref{families}. We spell out the
dependence on $t$ in the argument of \cite[Section~2.1]{BC}. Write
$E$ for the number of edges of an $\calF_t$-free graph on $N$ vertices,
and $d=E/(2N)$. For $d<2|V(F)|$ the bound is immediate. Otherwise
successively remove vertices of current degree below $d$, retaining
at least $E/2$ edges and minimum degree at least $d$.
Start with an oriented image of one edge of $F$ and extend along the
tree, with at least $d/2$ choices at each step. This gives
$\gg_F Nd^e$ injective embeddings. For each root placement there are
at most $(t-1)|\operatorname{Aut}(F)|$ such embeddings, by the
definition of the family. Hence $Nd^e\ll_F tN^r$. Using $r+u=e+1$
proves the upper side of \eqref{familyext}, with the trivial cap $N^2$.

Summing the resulting edge bound over $k$ colours gives
$R_k(\calF_t)\ll_F (kt^{1/e})^\gamma$, completing
\eqref{familydiag}. For the single graph of Theorem~\ref{yang}, the
same sum using \eqref{external} gives $R_k(H)\ll_H k^\gamma$.
Together with \eqref{diaglower} this proves the diagonal assertions.

\section{From spectrum to mixed Ramsey numbers}\label{transfer}

\subsection{A graph from several levels}

Keep the notation of Section~\ref{diagonal}. Suppose
$w=O((\log q)^{1/\gamma})$ and fix $w$ distinct levels.
For any one level we can subtract the prescribed constants from
the affine polynomials by translating each coefficient block by a
multiple of $X_0^mY_0^m$. This preserves uniformity. Thus, by a union
bound, the conclusion of Theorem~\ref{patterns} and the smoothing
of all $w$ levels hold with probability $1-O((w+1)/q)$.
Restrict the union graph to the intersection of the resulting opens.
Its order $M$ and density parameter $Q$ satisfy
\begin{equation}\label{host}
         M=q^b-O(wq^{b-1})\sim(wQ)^\gamma,\qquad Q=q^a/w .
\end{equation}
The levels are disjoint. Restricting a centred matrix to a principal
submatrix cannot increase its norm, and deleting loops from the
union costs at most one. Thus the simple adjacency matrix $A$ satisfies
\begin{equation}\label{hostnorm}
       \|A-Q^{-1}J\|\ll w q^{(b-a)/2}
          \ll D_*,\qquad D_*=\sqrt{w M/Q}.
\end{equation}
For $v$ the degree of any one internal position, $v\ge2$ by balance.
Any $v$ distinct vertices have at most $m^b w^v$ common neighbours,
by the observation after Theorem~\ref{patterns}. This test uses a
fixed number of vertices, independently of $t$.

We recall the consequence of \cite[Theorem~4]{Q28} that we need.
With $d=M/Q$ suppose for some fixed $B_*>1$, $C,\eta>0$ that
$M\le Q^{B_*}$, $\max\{\sqrt d,Q^\eta\}\le D_*\le d$, any $v$
distinct vertices have at most $D_* Q^{-\eta}$ common neighbours,
and for every vertex set $U$,
\begin{equation}\label{var}
                   \sum_y (d_U(y)-|U|/Q)^2\le C D_*^2 |U| ,
\end{equation}
where $d_U(y)$ is the degree into $U$. Then there are constants
$A_0,A_1$ depending only on $B_*,C,\eta,v$ such that for all large
$Q$ the number $i_j$ of independent $j$-sets satisfies
\begin{equation}\label{count}
        i_j\le(A_1 QD_*/j)^j\qquad (j\ge A_0 Q\log Q).
\end{equation}
Our graphs meet these hypotheses by \eqref{host} and \eqref{hostnorm},
applying the latter to the indicator of $U$. Take $B_*=\gamma+1$
and $0<\eta<\min\{1,(\gamma-1)/4\}$. In particular the polylogarithmic
bound on common neighbours is small enough uniformly in $w$.

\subsection{Two relabellings}

First let $T<t\le C_0(\log n)^u$, where $C_0$ is any fixed constant.
For this range take $e/u=\gamma$, so $w=O((\log n)^{1/\gamma})$.
The same argument applies to any fixed $t>T$ under balance alone.
Take $Q\sim\delta n/\log n$ by choosing a prime
$q\sim(w\delta n/\log n)^{1/a}$, with $\delta>0$ sufficiently small.
Then $w=O((\log q)^{1/\gamma})$ and
$j=\lceil A_0 Q\log Q\rceil\le n$, with $j\asymp n$.

By the relabelling argument of Alon and R\"odl~\cite[Lemma~3.1]{AR},
two independent uniform permutations of the graph have an expected
number of common independent $j$-sets at most
\[
        \frac{i_j^2}{\binom Mj}\le
        \left(\frac{A_1^2 wQ}{j}\right)^j=o(1),
\]
using $Q^2D_*^2=wMQ$ and $w=o(\log Q)$. Give each edge in the union
the first available colour and use the last colour for the complement.
The first colours avoid the specified targets and the last contains
no $K_n$. This proves a lower bound of order $(wn/\log n)^\gamma$
for $k=2$, hence for any bounded $k\ge2$.

\subsection{Shorter samples}

For larger $k$ we use a small extension of \cite[Lemma~12]{Q28}.
There are constants $c,c_0>0$ such that, for all sufficiently large $Q$
and $2\le l\le c_0 Q\log Q$, a uniform $l$-set is independent with
probability at most $\exp(-cl^2/Q)$. We detail the effect of $w$
since even a fixed prefactor would matter when $l^2/Q$ tends to zero.

Take $c_0=\eta$ and $l_0=\lceil32/\eta\rceil$. The average degree
is at least $d-\sqrt C D_*\ge d/2$ by \eqref{var}. For $2\le l<l_0$
test the first pair and take $c=1/(2l_0^2)<1/100$. Otherwise, starting
with every vertex available, repeatedly draw a uniform available
vertex and remove it and all its neighbours. With $u_i$ the number
available after $i$ draws and subsequent sizes zero if the procedure
stops, the probability in question is
\[
                        \E\prod_{i=0}^{l-1}\frac{u_i}{M-i}.
\]
Indeed the sampling probabilities cancel on each ordered independent
tuple. All factors are at most one. If $u_{\lfloor l/2\rfloor}\le
M\exp(-l/(16Q))$, the remaining factors give at most
$\exp(-l^2/(50Q))$ since $-\log(1-l/M)=o(l/Q)$.

Before that drop the conditional probability of drawing a vertex
with fewer than $u_i/(2Q)$ available neighbours is at most
\[
          O(w M Q/u_i^2)\le O\big((wQ/M)e^{l/(8Q)}\big)
                              \le Q^{-\eta/2}
\]
by \eqref{var} and \eqref{host}. Other draws reduce the available
set by a factor at most $1-1/(2Q)$. Avoiding the drop for the first
$\lfloor l/2\rfloor$ steps requires at least $l/4$ exceptional draws.
A union bound gives $2^l Q^{-\eta l/8}$. With $x=l^2/Q$
the logarithm of its ratio to $xe^{-x/50}$ is at most
\[
           l\log 2-(\eta/8)l\log Q+\log Q+(c_0/50)l\log Q
                         \longrightarrow -\infty
\]
uniformly, since $\eta l\ge32$. Adding the two contributions gives
at most $e^{-x/50}(1+o(x))\le e^{-x/100}$ for large $Q$.

Choose now $Q\sim\delta kn/\log(kn)$ by taking the largest prime
$q\le(w\delta kn/\log(kn))^{1/a}$. Thus $Q\le\delta kn/\log(kn)$,
$\log Q\sim\log(kn)$ and $\log M\le(\gamma+1)\log(kn)$ eventually.
Fix $\delta$ small enough that $c/\delta>\gamma+2$ and then $k_0$
large enough to have $n\le c_0Q\log Q$ for $k\ge k_0$.
The constants in the variance and counting bounds are independent
of this fixed choice of $\delta$. For $k$ independent relabellings
the expected number of common independent $n$-sets is at most
\[
                     M^n\exp(-ck n^2/Q)=o(1).
\]
Together with the two-colour case this gives
$\gg(wkn/\log(kn))^\gamma$ for all $k\ge2$.
For fixed $t$, \eqref{diaglower} also applies since
$r_k(H;K_n)\ge R_k(H)$. For $e/u=\gamma$ and $k\le n^B$ this proves
the lower bound in \eqref{familymixed} throughout the present range
of $t$.

\subsection{Many copies at the same roots}

We now use only standard random graph estimates. We prove the lower
bound for $1\le k\le n^B$ and $C_0(\log n)^{u/f}\le t\le n^B$
under $e/u=\gamma$. This suffices for the remaining range of
\eqref{familymixed} since $f\ge1$, and gives the lower side of
Corollary~\ref{one}. The constant $C_0=C_0(F,B)$ obtained here is then
used as the fixed cutoff in the preceding two subsections.

Take a maximal chain of tight sets
$\varnothing=S_0\subsetneq S_1\subsetneq\cdots\subsetneq S_h=A$,
where tight means $e_F(S)=\gamma|S|$. In this subsection $h$ denotes
the length of this chain. Form blocks $B_i=S_i\setminus S_{i-1}$ of
sizes $b_i$, with $\min b_i=f$. Block $i$ has the edges meeting $S_i$
that do not meet $S_{i-1}$. Its roots are the original roots and the
positions in later blocks. It has $\gamma b_i$ edges. For every
nonempty proper $Y\subset B_i$, the number of block edges meeting $Y$
is
\[
       e_F(Y\cup S_{i-1})-e_F(S_{i-1})>\gamma|Y|,
\]
by maximality. Thus the block is strictly balanced in the extension
sense. Indeed, retaining the roots and only a nonempty proper subset
of the internal positions leaves fewer edges per retained position
than $\gamma$, by applying this inequality to the omitted positions.

Let
\[
      M=\left\lfloor c_1 t^{1/u}(kn/\log n)^\gamma\right\rfloor,\qquad
      p=C_1\log n/(kn).
\]
We take $C_1$ large, then $0<c_1\le1$ small, and finally $C_0$ large.
In $G(M,p)$ at any given root placement, the expected number of
labelled extensions of block $i$ is asymptotic to
$(Mp^\gamma)^{b_i}$, with $Mp^\gamma\sim c_1 C_1^\gamma t^{1/u}$.
This mean exceeds any prescribed constant times $\log M$ after
choosing $C_0$, since $b_i\ge f$ and $\log M=O_{F,B}(\log n)$.
Use Spencer's theorem~\cite[Theorem~2]{Sp}, as stated in
\cite[Section~1.1, (3)]{SW}. For ungrounded blocks use
\cite[Theorem~1(ii)]{SW}, where a mean tending to infinity suffices
for fixed relative error; an unused isolated root covers the case
of an empty root set. With probability $1-o(1)$ the number
of extensions is at most $2(Mp^\gamma)^{b_i}$ simultaneously for
all blocks and all root placements. Counting labelled maps instead
of copies multiplies both the count and the mean by the same fixed
automorphism factor. Fill the blocks in reverse order. The product
of the bounds is $2^h(Mp^\gamma)^u<t$ by the choice of $c_1$.
In particular the event $\mathcal E$ that the graph avoids
$\calF_t$ has probability $1-o(1)$.

\paragraph{Conditioning one colour at a time.}
A union bound on the failure of $\mathcal E$ would require a rate
depending on $k$. Instead take $k$ independent graphs, each with law
$G(M,p)$ conditioned on $\mathcal E$. For an $n$-set let $Z$ be its
edge count in one graph and let $\mu=p\binom n2$. We claim
\[
                       \pr(Z=0\mid\mathcal E)\le e^{-\mu/10}.
\]
For $\mu\ge1$ this follows from the unconditioned bound $e^{-\mu}$
and $\pr(\mathcal E)=1-o(1)$. For $\mu<1$, the total edge count
is at least half its mean with probability $1-o(1)$, also after
conditioning, since $pM^2\to\infty$. Let $Z_0$ count all edges.
The event $\mathcal E$ is invariant under permutations, so
\[
             \E(Z\mid\mathcal E)
               =\frac{\binom n2}{\binom M2}\E(Z_0\mid\mathcal E)
               \ge(1-o(1))\mu/2.
\]
Moreover
$\E(Z^2\mid\mathcal E)\le(1+o(1))(\mu+\mu^2)$ by the unconditioned
second moment. Cauchy's inequality now gives conditional probability
at least $\mu/10$ of a hit.

Thus the expected number of sets missed by all $k$ graphs is at most
$M^n e^{-k\mu/10}=o(1)$, by choosing $C_1$ large enough in terms of
the polynomial bound on $M$. Colour edges as before. This finishes
the mixed lower bounds.

For the single power there is also a direct observation. Even without
balance, if $\gamma=e/u>1$ and $t\ge C_0\log n$, the same $M,p$
give a lower bound of order $M$ for $r_k(F^{(t)};K_n)$ in the
polynomial range. At fixed roots in one unconditioned graph the
expected number of unordered packs of $t$ internally disjoint
extensions is at most
$(M^u p^e)^t/t!$, after dropping root--root edges.
This is exponentially small in $t$ for small $c_1$, so a union
bound over the $kM^r$ tests suffices. The final-colour clique
bound follows directly from independence.

\subsection{Sparse neighbourhoods}

We finish the mixed upper bounds together. Suppose that the target,
possibly a family, has extremal number at most $C_* z N^{2-1/\gamma}$
on $N$ vertices, with $z\ge1$ and $C_*\ge1$. Use $z=1$ in \eqref{external}
and $z=t^{1/e}$ in \eqref{familyext}. Consider the union $G$
of the first $k$ colours in a colouring on
\[
         M=\left\lceil C(kzn/\log n)^\gamma\right\rceil,\qquad
         p=kz M^{-1/\gamma}.
\]
If these colours avoid their targets, the average degree is $O(Mp)$.
Retain at least half the vertices with degree at most an integer
$\Delta=\lceil4C_*Mp\rceil\asymp Mp$. Applying the same extremal estimate to the
neighbourhood in each colour shows that each neighbourhood of the
retained graph spans at most
\[
            O(kz\Delta^{2-1/\gamma})=O(\Delta^2 p^{1-1/\gamma})
\]
edges. Use Alon, Krivelevich and Sudakov~\cite[Theorem~1.1]{AKS} with
$f=c_* p^{-(1-1/\gamma)}$ for a small constant $c_*>0$. We have
$f\to\infty$ and $f=o(\Delta)$ since
$\Delta\asymp(kz)^\gamma p^{1-\gamma}$ and $p\to0$. A disjoint star
of degree $\Delta$ may be added to set the maximum degree exactly.
The chromatic number is $O(\Delta/\log f)$, so the retained vertices
contain an independent set of size $\gg p^{-1}\log(1/p)$.
As $p\sim C^{-1/\gamma}\log n/n$, this is at least $n$ for $C$
large enough. The constants are uniform in $k,z$. This proves the
remaining assertions of Theorems~\ref{yang} and~\ref{families} and
Corollary~\ref{one}.

\section{An exponential threshold for bicliques}\label{biclique}

The mixed bound below uses a specific intermediate result of \cite[Sections~5--6]{Q24}. We state the input in full because an existence theorem for a colouring would give no spectral information about an individual colour.

\paragraph{Construction input.}
Fix $s\ge2$, take $q$ through large primes, and write $L=L_2(s)$ as defined in \cite[Section~6]{Q24}, where $L\le\Lambda^s 2^{84\sqrt s}$. There are fixed integers $b\ge s$, $D=b-s$, and bounded-degree polynomial spaces with the following properties. Cut out $X_0\subseteq\AAff^b$ by $D$ independent uniform polynomials in the specified spaces, each of which contains all affine linear forms. There is an evaluation map $x\mapsto v_x$ whose coordinates include $1,x_1,\ldots,x_b$ and have bounded degree. Choose a uniform symmetric bilinear form $B$ on this evaluation space independently. With probability $1-o(1)$, there is a subset $X'\subseteq X_0(\FF_q)$ of size $(1+o(1))q^s$ on which the graph
\[
                x\ne y,\qquad B(v_x,v_y)=0
\]
is $K_{s,L+1}$-free.

For $s\ge32$ this is exactly the independent-evaluation subset in \cite[Lemma~10]{Q24} together with the simultaneous width calculation in its Section~6, with $d=2,S=s$ there. The $\mathcal C,\mathcal H$ and terminal spaces contain the required affine forms, and the map uses $\mathcal H$. The constant colour pattern zero suffices here. For $s<32$ the fallback in that section uses $X_0=\AAff^s$ and all monomials through degree $8s^2$. In particular all presentation bounds are fixed as $q$ grows. We will use the geometric variety before cleaning and restrict the final matrix to the cleaned points.

\subsection{The boundary of a random slice}
With probability $1-O_s(1/q)$ the affine zero scheme $X_0$ is smooth of dimension $s$ if nonempty. Indeed at a fixed geometric point, the $D$ values and the $D\times b$ Jacobian constitute independent linear tests by the affine linear coefficients. Vanishing and rank deficiency cost $D+(b-D+1)=b+1$ dimensions. The point contributes $b$ dimensions, so projecting the resulting incidence to the coefficients gives the bound by Section~\ref{deletion}. For $D=0$ there is nothing to check.

Fix a nonempty smooth outcome. Let $X$ be its reduced projective closure in the $v$-coordinates. Write $Z_0$ for the constant projective coordinate. On its affine chart the image is a closed graph over $X_0$ because of the linear coordinates. Since the finite field is perfect, the smooth scheme $X_0$ is
geometrically reduced. Its image is a closed graph in the affine
chart, so the reduced closure satisfies scheme-theoretically
$X\cap\{Z_0\ne0\}=v(X_0)$. Thus $X_0$ is a dense open of $X$.
Every component of $X$ has dimension $s$. For $B$ in its $N$-dimensional parameter space consider
\begin{equation}\label{crit}
 B(v_x,v_y)=0,\qquad B(dv_x(T_xX_0),v_y)=0
                         \quad(x\in X_0,\ y\in X),
\end{equation}
where $v_y$ now denotes any representative of the projective point $y$. These are $s+1$ independent conditions everywhere, by the same multiplication argument as in Lemma~\ref{smoothing}. The incidence is the total space of a vector bundle over $X_0\times X$. It has dimension $N+s-1$ and its restriction to $y\in X_0$ is dense. In particular the closure $W_0$ of the projection of the latter restriction to $(B,x)$ contains the projection of the entire incidence. The closure is taken with $B$ varying.

The closed set $W_0$ has cumulative degree bounded in terms of $s$ only. On the affine restriction use the raw equations $f_i$ at $x,y$, the value equation, and
\[
             \nabla_x B(v_x,v_y)=\sum_{i=1}^D\lambda_i\nabla f_i(x).
\]
This affine system in $(B,x,y,\lambda)$ has uniformly bounded presentation and projects onto the desired affine critical image. Use cumulative B\'ezout with the raw equations fixed, then the fact that the closure of a linear projection does not increase cumulative degree. For the latter, let $Y$ be the image closure of an irreducible
component. A general complementary affine slice avoids the loci at
infinity, outside a dense open of the image, and in the singular locus
of $Y$. On the smooth locus it is transverse: for a fixed smooth point
the nontransverse incidences impose one additional condition beyond
containing that point. This argument works in arbitrary characteristic.
The slice therefore meets $Y$ in $\deg(Y)$ distinct reduced points.
Their disjoint nonempty fibres contribute at least that many components
to the corresponding linear cut upstairs, whose degree is bounded by
B\'ezout.

\paragraph{Choosing one affine open.}
An affine closed set of cumulative degree $E$ admits a polynomial of degree at most $E$ vanishing on it but nonzero at any given outside point. To see this on a component of dimension $h$ in $\AAff^n$, project to $\AAff^{h+1}$ from a general $(n-h-2)$-plane at infinity, or use the identity for a hypersurface. Projection from the outside point to the hyperplane at infinity is
regular on the projective component and restricts to the identity on
its boundary. Hence that boundary lies in the closure of the directions
from the point to the affine component. This closure has dimension at
most $h$, and a general centre misses it. The centre therefore misses
the projective component, and the fibre through the outside point also
misses the component. Projection of the projective component is finite since a positive-dimensional projective fibre would meet the centre. The affine restriction is a base change of this finite projective
map, so its image is a closed hypersurface of degree at most the
component degree. Pull back its equation and multiply over components, using $1$ for the empty set.

Choose such a bounded degree for $W_0$. The space of polynomials through that degree vanishing on $W_0$ has a rational basis by Frobenius invariance and uniqueness of reduced row echelon form. For each geometric component $C$ of $X_0$, $\AAff^N\times C$ has larger dimension than $W_0$. Vanishing on this entire product is therefore a proper linear condition on the polynomial space. There are only boundedly many components, by B\'ezout. For $q$ large we may choose one rational polynomial $f(B,x)$ vanishing on $W_0$ but avoiding all these conditions, since each excludes at most a $1/q$ fraction.

For each $C$ now fix a geometric $x_C$ for which $f(\cdot,x_C)$ is nonzero. The polynomial root bound over the rational grid shows that with probability $1-O_s(1/q)$ over $B$, none of the values $f(B,x_C)$ vanish. This works with geometric coefficients. Then $U=X_0\cap\{f(B,x)\ne0\}$ loses only $O_s(q^{s-1})$ rational points by the degree and point bounds. It has a bounded affine presentation using one inverse variable. On $U\times X$, at each incidence the raw equations and the incidence together have first-variable Jacobian of rank $D+1$, by \eqref{crit}. Here $D+1=b-s+1<b$ since $s\ge2$. On a chart of $X$ an invertible
$(D+1)$-minor makes the raw equations and incidence a standard smooth
presentation over that chart \cite[Tag~00T7]{Stacks}. This is valid over
an arbitrary base ring, so the second projection is smooth of relative
dimension $s-1$ even at singular boundary points of $X$.

\begin{proof}[Proof of Theorem~\ref{exp}]
The preceding high-probability estimates and the construction input hold simultaneously for some outcome. Apply Theorem~\ref{norm} with $c=1$ on $U$, restrict both indices to $X'\cap U(\FF_q)$, and remove loops. This gives a $K_{s,L+1}$-free graph on $M=(1+o(1))q^s$ vertices with
\[
                     \|A-q^{-1}J\|\ll_s q^{(s-1)/2}.
\]
Any $s$ distinct vertices have at most $L$ common neighbours.
Thus the two-relabelling and short-sample arguments in
Section~\ref{transfer} apply with $w=1$, $Q=q$ and $\gamma=s$.
For $t>(s-1)!$ the full assertion is \cite[Theorem~3]{Q28}.
The remaining integers satisfy $L<t\le(s-1)!$, so the factors
depending on $t$ can be absorbed into constants depending only on $s$.
Use the K\H{o}v\'ari--S\'os--Tur\'an bound~\cite{KST} in the
sparse-neighbourhood argument for the upper side.
\end{proof}

\paragraph{Limits.}
The spectral estimate after deletion is for fixed geometric parameters. The constants may grow rapidly with the presentation. The argument leaves open the order for a fixed power against a clique
with just one forbidden colour. For a growing power, proving an upper
bound for the family does not prove one for its single member with
internally disjoint copies.

\paragraph{Finite checks and scope.}
The accompanying \texttt{verify.py} checks finite parameter estimates,
small rooted graphs and symmetric interpolation in characteristic two.
These checks do not verify the geometric arguments or asymptotic
claims. The proofs are given in the text; no Lean formalization is
included.

\paragraph{AI assistance.}
AI assisted with research, proof development, verification and writing.

\end{document}